\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.00in,top=.82in,bottom=.82in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,enumitem,tikz,microtype}
\usetikzlibrary{arrows.meta,positioning}
\usepackage{hyperref}
\definecolor{ink}{HTML}{203B4B}
\definecolor{teal}{HTML}{1B615D}
\definecolor{wash}{HTML}{ECF4F1}
\hypersetup{colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
pdftitle={Proper correspondence coloring below the degeneracy scale for graphs with excluded clique minors},
pdfauthor={Qian Peng and Peiwei Wu},pdfkeywords={correspondence coloring, clique minors, independent sets, graph minors}}
\setlist[enumerate]{label=\textup{(\alph*)},leftmargin=*,itemsep=1pt,topsep=3pt,parsep=0pt}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newcommand{\DP}{\chi_{\mathrm{DP}}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\arx}[2]{\href{https://arxiv.org/abs/#1}{#2}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\title{\fontsize{16}{19}\selectfont\bfseries Proper correspondence coloring below the degeneracy scale\protect\\ for graphs with excluded clique minors}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}\and Peiwei Wu}
\date{December 10, 2026}
\begin{document}
\maketitle

\begin{abstract}
Every graph with no \(K_T\) minor has proper correspondence chromatic number
\(o(T\sqrt{\ln T})\) as \(T\to\infty\), uniformly in its order. For every fixed
\(\eta>0\) we save a factor of \((\ln\log^* T)^{1/(3+\eta)}\) over the degeneracy
bound, up to a constant depending on \(\eta\).
On \(n\) vertices we first prove \(O_B(n/\ln\log^* n)\) when the Hadwiger number is at
most \(Bn/\sqrt{\ln n}\). The proof counts conflicts at distinct colors in one fiber.
Packing connected pieces according to the clique minors they contain then reduces a graph
of arbitrary order to a smaller graph whose degrees we can control.
We also show that \(O_D(n/\sqrt{\ln n})\) colors suffice if the host has clique number
at most \(D\sqrt{\ln n}\), and identify the cliques of mutually matched colors that any
obstruction at this scale must contain.
\end{abstract}

\section*{Introduction}
In correspondence coloring each edge forbids a matching between the colors at its ends.
A graph with no \(K_T\) minor has degeneracy \(O(T\sqrt{\ln T})\) by the edge bounds of
Kostochka and Thomason~\cite{kost,t84,t01}, so a greedy choice of colors works at that scale.
The dense examples behind the edge bound already occur on \(\Theta(T\sqrt{\ln T})\) vertices.
Our first task is to save colors on graphs of this order under arbitrary edge matchings.
The second is to preserve enough of that saving when the graph has arbitrarily many vertices.
Together they yield a factor tending to infinity over the greedy bound. A linear bound in
\(T\) for proper correspondence coloring remains open.

All graphs are finite and simple. A clique minor of order \(t\) consists
of \(t\) disjoint nonempty connected vertex sets pairwise joined by edges.
Write \(h(G)\) for the largest such \(t\) and \(\DP(G)\) for the proper
correspondence chromatic number. For integer \(T\ge3\) we use
\[
 D(T)=T\sqrt{\ln T}, \qquad
 u(t)=\ln\bigl(\max\{\e,\log^* t\}\bigr), \qquad
 \log^* t=\min\{i\ge0:\log_2^{(i)}t\le1\}.
\]
The cutoff in \(u\) covers small arguments. Order estimates involving
\(\ln n\) are stated for \(n\ge2\).

\begin{theorem}[Small order]\label{th:small}
Fix \(B>0\). If \(J\) has \(n\) vertices and \(h(J)\le Bn/\sqrt{\ln n}\),
then \(\DP(J)=O_B(n/u(n))\). More precisely, consider a cover of fold \(L\)
and an upper bound \(M\le n\) on \(\Delta(J)\). Put \(R=n/L\) and
\(b=M/L\), so \(M=bn/R\). If \(R\ge2\) and \(b\ge1\), a proper section
exists whenever
\begin{equation}\label{eq:degree}
                    u(n)\ge C_B(1+b+\ln R).
\end{equation}
When \(M<L\), greedy coloring suffices.
\end{theorem}

\begin{theorem}[Arbitrary order]\label{th:global}
For each fixed \(\eta>0\), every graph \(G\) with \(h(G)<T\), \(T\ge3\),
satisfies
\[
                 \DP(G)=O_\eta\!\left(D(T)/u(T)^{1/(3+\eta)}\right).
\]
\end{theorem}

An \(L\)-fold correspondence cover gives each vertex \(v\) a fiber
\(L(v)\) of \(L\) colors, also called tokens. Edges between two fibers
form a matching supported on a host edge. The resulting \emph{external cover graph} \(H\)
has each fiber as an independent set.
A partial section meets each fiber at most once and spans no edge of \(H\).
A proper section meets every fiber. The least fold for which every cover
has a proper section is \(\DP(G)\). Deleting excess colors allows larger
fibers. Completing partial matchings adds constraints and is legitimate
in the proof of Theorem~\ref{th:small}. In Theorem~\ref{th:entropy} the
hypothesis is on the given matchings, which may be partial.

The matchings can prevent a palette from being identified across even a short cycle.
For example, take two colors per vertex of a four-cycle, match equal colors on three
edges, and transpose the colors on the fourth. Following the three identity edges forces
alternation, and the last matching forbids the resulting pair~\cite{dp}.
For ordinary and list coloring, Norin, Postle and Song~\cite{nps} and Norin and Postle~\cite{np}
used disjoint dense pieces to improve on the degeneracy bound. Delcourt and Postle~\cite{del}
reduced linear ordinary coloring to a problem on small graphs. The separator extension
argument of Peng and Wu~\cite{reduction} retains a correspondence-coloring obstruction in
a highly connected induced subgraph. We recall its proof in Section~\ref{sec:transfer}.

A sample can leave many colors at each vertex and still leave too many conflicts for a
proper section. We track edges incident with distinct colors in the same fiber. This lets
us remove the remaining triangles while keeping enough colors of low external degree
to apply Anderson, Bernshteyn and Dhawan~\cite{abd}. For the passage to arbitrary order,
pieces that supply a larger clique minor need fewer partner pieces. Counting them separately
by minor order bounds the size of a witness. Its degree distribution then brings the
small-order estimate back into play (Figure~\ref{fig:route}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,
 box/.style={draw=teal!65,fill=wash,rounded corners=2pt,align=center,
             text width=3.78cm,minimum height=1.02cm,inner sep=3pt,font=\small},
 arr/.style={->,draw=ink,line width=.7pt}]
\node[box] (m) at (0,0) {Minor density and\\block contraction};
\node[box] (b) at (5,0) {Pivot boxes and\\distinct roots};
\node[box] (p) at (10,0) {Small-order coloring\\(Theorem~\ref{th:small})};
\node[box] (c) at (0,-1.60) {Separator extension};
\node[box] (s) at (5,-1.60) {Piece packing and\\the degree quantile};
\node[box] (t) at (10,-1.60) {Arbitrary-order coloring\\(Theorem~\ref{th:global})};
\draw[arr] (m)--(b); \draw[arr] (b)--(p);
\draw[arr] (c)--(s); \draw[arr] (s)--(t); \draw[arr] (p)--(t);
\end{tikzpicture}
\caption{Packing bounds the order of a witness. Precoloring its highest-degree vertices
then makes the degree-sensitive form of Theorem~\ref{th:small} applicable.}\label{fig:route}
\end{figure}

There is a stronger conclusion when large sets in a color neighborhood have many independent
subsets. Bernshteyn~\cite{bern} studied partial colorings for hosts of bounded clique number.
Dvo\v{r}\'ak and Yepremyan~\cite[Theorems 1.1 and 2.2]{dy} formulated an independent-set
criterion for a given cover and applied it to random hosts. Our Theorem~\ref{th:entropy} is a
specialization of their criterion. Section~\ref{sec:entropy} gives the parameter substitution
and Appendix~\ref{app:entropy} gives a direct proof. On hosts of order \(\Theta(D(T))\) it gives
an \(O(T)\) bound even for clique number \(O(\sqrt{\ln n})\).
Theorem~\ref{th:fixed} treats missing edges on fixed fractions of the vertex set.

\section{Missing edges in large minors}\label{sec:minor}
Fix \(B>0\) and a graph \(J\) as in Theorem~\ref{th:small}. For \(0<v\le1\) put
\[
 \gamma=\exp[-(1000(B+1)/v)^2],\qquad d_B(v)=\gamma^2/4,\qquad
 M_B(v)=\left\lceil\exp[(10^4(B+1)/v)^2]\right\rceil .
\]
\begin{lemma}\label{lem:minor}
If \(n\ge M_B(v)\), every minor of \(J\) of order \(m\ge vn\) misses at least
\(d_B(v)\binom m2\) edges.
\end{lemma}
\begin{proof}
Let \(F\) be a minor of order \(m\ge vn\), and put
\[
 A=(B+1)/v,\qquad t=\floor{Bn/\sqrt{\ln n}}+1,\qquad
 \ell=\floor{m/(9t)}.
\]
From \(n\ge M_B(v)\) we have \(t\le(B+1)n/\sqrt{\ln n}\) and
\(m/(9t)\ge\sqrt{\ln n}/(9A)>2\). In particular \(m\ge9t\) and
\(\ell\ge\sqrt{\ln n}/(18A)\). Write \(q\) for the fraction of missing pairs in \(F\).
If \(q<d_B(v)\), then \(70q\le\exp[-(1000A)^2]\), so
\[
 6t(70q)^{\ell^2}\le 6t\,n^{-(1000/18)^2}<1.
\]
Norin and Postle~\cite[Lemma 3.1]{np} now give a \(K_t\) minor in \(F\).
It would also be a minor of \(J\), whereas \(t>Bn/\sqrt{\ln n}\).
\end{proof}

\section{A finite encoding for independent-set counts}\label{sec:encoding}
The hyperedges used below will be the independent sets of a specified size
in the base graph. An avoiding set in this hypergraph is thus a set in which
the desired independent set cannot be found. All sets in density counts
are unordered.
\begin{lemma}\label{lem:container}
Let a \(k\)-uniform hypergraph have ground set of order \(n\). Suppose each
domain of size at least \(an\) spans at least \(n^k/P\) edges, where \(P\ge1\).
Fix \(U\) of size \(N\ge a_0n\), and put \(d=\ceil{4k^2P}\). An avoiding
subset of \(U\) lies in the union of at most \(d\) recorded vertices and a
set of size less than \(an\) determined by those records in order.
If \(N\ge2d\), \(d\le t\le N\) and \(2a\le a_0\), the probability that a
uniform \(t\)-subset of \(U\) avoids every edge is at most
\begin{equation}\label{eq:container}
                         (d+1)t^d(2a/a_0)^{t-d}.
\end{equation}
\end{lemma}
\begin{proof}
Fix an avoiding set and an order for ties. Start a run whenever the current
domain has size at least \(an\), using the original edges in that domain.
Inspect a vertex of maximum degree and delete it from the domain. If it is
in the avoiding set, record it and pass to its link. Otherwise discard the
edges through it. Leave all uninspected vertices in the domain, including
isolates of a link. Restart after at least \(N/(2kP)\) deletions in this run.

At rank \(i\) measure the current edge count in units of \(N^i\). It starts
at least \(1/P\) at each restart. One discard loses at most \(1/N\) in
these units. The largest degree is at least the edge count divided by
\(N\), so taking a link cannot decrease the normalized count. Until the
deletion goal there are still edges. The remaining avoiding vertices
avoid the new link at each record, so a record giving a nonempty rank-zero
link is impossible. Each run reaches the deletion goal, with at most
\(k\) records, also when \(k=1\). There are at most \(2kP+1\) runs.

Replay the inspections, recording a vertex when it is the next record.
Equivalently test membership in the entire set of records. An inspected
vertex leaves the domain permanently, so it cannot first be discarded and
then recorded later. The two decoders make identical decisions, including at
a restart. The records together with the final domain cover the avoiding set.

There are at most \(N^j\) candidate ordered lists with \(j\) distinct
records. Their inclusion in the sample has probability at most \((t/N)^j\).
Conditional just on their inclusion, the remaining sample is uniform on
the other vertices. For a valid list its specified final domain has sampling
fraction at most \(an/(N-j)\le2a/a_0\). Summing this bound for \(0\le j\le d\)
gives~\eqref{eq:container}.
\end{proof}
We shall use \(a=a_0g^2/16\), \(0<g\le1\), and
\(t_0(d,g)=\ceil{(16(d+1)/g)^4}\). For \(t\ge t_0(d,g)\),
\eqref{eq:container} is at most \(g^t\). Indeed \(t-d\ge t/2\) and
\((d+1)t^d\le\exp((d+1)\sqrt{t})\le2^t\), while
\(2\sqrt{2a/a_0}\le g\).

\section{Supersaturation by block contraction}\label{sec:blocks}
A missing edge between two contractions certifies the absence of
\emph{all} edges between their branch sets. We use this observation to
double the size of an independent set. The recursive call only has to make
the two branch sets available.
\begin{proposition}\label{prop:super}
For every power of two \(b\) and \(0<a\le1\) there is \(P_b(a)\) such that,
for \(n\ge P_b(a)\), every subset of \(J\) of size at least \(an\) contains
at least \(n^b/P_b(a)\) independent \(b\)-sets. One may take
\(P_1(a)=\ceil{2/a}\). For the step from \(k\) to \(2k\) set
\[
\begin{gathered}
 \tau=1/(8k),\quad g=\tau/16,\quad a'=ag^2/16,\quad
 P=P_k(a'),\quad d=\ceil{4k^2P},\\
 M=\ceil{2t_0(d,g)/\tau},\quad K=5k^2,\quad w=a/(16K),\quad
 p_c=d_B(w)/(8192K^2).
\end{gathered}
\]
These choices give
\begin{align}
 P_{2k}(a)&=\left\lceil 1+P+M_B(w)+10(d+M+1)/a+(4M/a)^{2k}/p_c\right\rceil ,
 \label{eq:rec}\\
 P_b(a)&\le\exp[(4X)^{b+2}],\qquad
 X=(2^{40}(B+2)b/a)^{10(b+1)}.\label{eq:size}
\end{align}
\end{proposition}
\begin{proof}
The assertion for \(b=1\) follows by counting vertices. Partition a uniform
permutation of a set \(U\), of size \(m\ge an\), into \(H_0=\floor{m/M}\)
full blocks and a remainder. A block is good if every subset of it of size
\(h=\ceil{\tau M}\) contains an independent \(k\)-set. Any \(h\) specified
positions in a block form a uniform \(h\)-subset of \(U\). The induction
hypothesis at \(a'\) and Lemma~\ref{lem:container} give bad probability at
most \(\binom Mh g^h\le(\e g/\tau)^h<1/8\), since \(m\ge2d\) and
\(h\ge t_0(d,g)\). With probability at least \(3/4\) at least half the
blocks are good. Call a block winning if it contains an independent
\(2k\)-set. If at least \(H_0/4\) win, two uniform distinct blocks have a
winning union with probability at least \(1/4\).

Otherwise, on the half-good event at least \(H_0/4\) blocks are good and
nonwinning. In one such block repeatedly work in the graph on the remaining
vertices while at least \(M/2\) remain. It has fewer than \(2k\) components,
so the largest has size at least \(M/(4k)\) and contains an independent
\(k\)-set. A shortest path is induced, and alternate vertices on it are
independent. Its length is at most \(4k-2\). Join one of the selected
vertices to the others by shortest paths and remove their union. This is
a connected set of size at most \(1+(k-1)(4k-2)\le K\). We obtain at least
\(M/(2K)\) disjoint connected sets in each good nonwinning block.

Delete all other vertices and contract the selected sets, keeping all
edges between different sets. The resulting minor has order
\(z\ge H_0M/(8K)\ge wn\), since \(H_0M\ge m-M\ge m/2\).
Here \(z\ge2\) by~\eqref{eq:rec}. By Lemma~\ref{lem:minor} at least
\(d_B(w)z^2/4\) pairs of its vertices are nonadjacent. Each such pair
supplies an independent \(2k\)-set by taking the two selected \(k\)-sets.
Its two blocks are distinct since neither wins. At most \(M^2\) pairs can
come from any one block pair, so a uniform distinct block pair succeeds
with probability at least \(d_B(w)/(256K^2)\).

After averaging over the partition, the union is a uniform \(2M\)-subset
of \(U\). The alternatives above give success probability at least \(p_c\).
A fixed \(2k\)-set is included with probability at most \((2M/m)^{2k}\).
Hence there are at least \(p_c(m/(2M))^{2k}\) independent \(2k\)-sets.
This proves~\eqref{eq:rec}.

For~\eqref{eq:size}, each descent divides the order fraction by
\(16(128k)^2\le2^{20}b^2\). In at most \(b\) steps every fraction is
at least \(a_m=a/(2^{20}b^2)^b\), and \(w\ge a_m/(80b^2)\). At one step
\(d+1\le6b^2(P+1)\) and \(M+1\le(2^{20}b^4(P+1))^6\), by substitution
in \(t_0\). Write \(Q=2^{40}(B+2)b/a\). Then \(a_m^{-1}\le Q^{2b+1}\) and
\(10^4(B+1)80b^2\le Q^2\). The logarithms of \(M_B(w)\) and \(1/p_c\)
are bounded respectively by \(\ln 2+Q^{4b+6}\) and
\(\ln(32768(5b^2)^2)+2Q^{4b+6}\), both less than \(X/4\). Also
\(40(2^{20}b^4)^6/a_m\le Q^{2b+26}\). Its logarithm times \(2b+1\)
is less than \(X/4\), as is \(6(2b+1)\). Bounding the logarithm of the
sum in~\eqref{eq:rec}, including the ceiling, by its largest logarithm
plus \(\ln8\) gives \(\ln(2P_{\rm new})\le2X(1+\ln(2P))\).
The initial logarithm is at most \(X\). Iteration gives~\eqref{eq:size}.
\end{proof}

\section{Thinning in transversal boxes}\label{sec:boxes}
A pivot \(v\) identifies each fiber with \(L(v)\) by a bijection. Use
the completed matching on an edge, any bijection on a nonedge, and the
identity at \(v\). Equal images partition the cover into \(L\)
\emph{boxes}, each projecting bijectively to the host. Two ends of
an external edge that land in the same box cannot survive if the retained
part projects to an independent set of the host. Later boxes overlap
earlier ones, so their surviving entries need not form a uniform sample.

Write \(E(z)=2^z\) and \(E^{(j)}\) for its \(j\)-fold iterate.
The following construction works conditional on \emph{any} fixed
sequence of the \(r\) pivots, including repeated pivots.
\begin{lemma}[Thinning]\label{lem:separation}
Let \(s\ge\max(2^{64},B)\) be an integer, \(r\ge1\) an integer,
and \(0<\zeta<1\). Suppose \(r\le s^3,\ r/\zeta\le s^5\), and
\begin{equation}\label{eq:height}
                 \log^* n\ge 6r+\log^*s+3 .
\end{equation}
Set \(S_r=s,\ S_{j-1}=S_jE^{(5)}(S_j)\) backwards and \(P=s/n\).
Sample each token independently with probability \(S_0/n\).
Further deletions produce a random subset \(Y\) with the following properties.
In every processed box its projection is independent. Each token belongs
to \(Y\) with probability in \([(1-\zeta)P,P]\).
Any \(t\) tokens in distinct boxes in each of the \(r\) partitions
belong jointly to \(Y\) with probability at most \(P^t\).
\end{lemma}
\begin{proof}
Put \(\xi=\zeta/r\). At layer \(j\) write \(v=S_j\), take \(b_0\) the
least power of two at least \(16v/\xi\), and put
\[
 g=(1000rb_0v)^{-1},\qquad a=g^2/16,\qquad
 A=P_{b_0}(a),\qquad d_0=\ceil{4b_0^2A}.
\]
A budget of \(q\) ordinary colors suffices for the estimates below provided
\begin{equation}\label{eq:budget}
 q\ \ge\ 16rb_0\bigl(t_0(d_0,g)+\ceil{\log_2(4/\xi)}+r+1\bigr),
 \qquad n\ge\max(A,2d_0,S_0).
\end{equation}
Here \(q=E^{(5)}(v)\). To check its size, \(b_0\le32v^6\le v^7\),
\(1/g\le v^{12}\), and \(1/a\le v^{25}\). In~\eqref{eq:size} the base
\(2^{40}(B+2)b_0/a\) is at most \(v^{35}\), whence
\(\log_2 X\le v^9\) and \(\log_2\log_2 A\le v^{17}\le 2^v\).
Thus \(A\le E^{(3)}(v)\). The budget in~\eqref{eq:budget} grows only polynomially in \(v\)
and \(A\), since \(d_0+1\le 6v^{14}(A+1)\) and
\(t_0(d_0,g)\le 1+[96v^{26}(A+1)]^4\). These bounds give
\eqref{eq:budget} since \(q\ge E^{(4)}(v)\) and \(v\ge2^{64}\).
Also \(S_{j-1}\le E^{(6)}(v)\). The iterated logarithm of
\(E^{(6r+2)}(s)\) is \(6r+2+\log^*s\), strictly less than \(\log^*n\).
In particular \(n>E^{(2)}(S_0)\).

Start by retaining each token independently with probability \(S_0/n\).
In each current box color the host projection of the present tokens with
\(q\) colors by a fixed rule, allowing empty classes. Keep one class
uniformly, independently between boxes conditional on the past. Empty
a box if it cannot be colored. Independence of the retained projection
persists under later deletions. At distinct current boxes the probability
of retaining a fixed tuple of \(t\) present entries is at most \(q^{-t}\).
Induction gives the separated-tuple bound with \(S_j/n\) after layer \(j\).

For a lower marginal, fix a token \(x\) in the current box, write
\(p=S_{j-1}/n\), \(S=np=qv\), and let \(A_x\) mean that \(x\) is
present before the step. Set aside entries of this box lying in any old
box of \(x\). They can be colored with at most \(r\) private colors,
one per old box. At the first step set aside just \(x\) if present.
Each residual entry is separated from \(x\) in every old partition.
The expectation of the residual size times \(\mathbf{1}_{A_x}\) is at most
\(np^2\). Hence the probability of \(A_x\) and residual size greater
than \(2S/\xi\) is at most \(\xi p/2\).

In a smaller residual, greedily remove independent \(b_0\)-sets, using
one color per set. This costs at most \(2S/(\xi b_0)\le q/8\) colors.
Since \(r\le q/8\), failure of a \(q\)-coloring leaves at least \(q/2\)
tokens with no independent \(b_0\)-set in projection. Each old box
contains fewer than \(b_0\) of these tokens. Select an entry and discard
entries in its old boxes, at most \(rb_0\) per selection (one at the first
layer). This yields \(t=\floor{q/(4rb_0)}\) entries separated from each
other and from \(x\) in all old partitions.

The current box is a fixed transversal. By Lemma~\ref{lem:container} with
\(a_0=1\) and Proposition~\ref{prop:super}, at most \(\binom ntg^t\)
of its \(t\)-subsets have no independent \(b_0\)-set in projection.
Here \(t\ge t_0(d_0,g)\) by~\eqref{eq:budget}. Sum over just the separated
candidates. Each candidate survives together with \(x\) to the start of
the layer with probability at most \(p^{t+1}\). Their total contribution is
\[
 p\binom nt g^tp^t\le p(\e Sg/t)^t\le p4^{-t}\le \xi p/2,
\]
since \(t\ge q/(8rb_0)\) and \(t\ge\log_2(4/\xi)\). Together the two bounds give
\[
 \Pr\bigl(A_x\cap\{\text{the current box has no proper \(q\)-coloring}\}\bigr)\le\xi p .
\]
The private colors set aside for \(x\) only witness the existence of a coloring. The actual
choice uses the same fixed rule for every token in the box. On a colorable box containing
\(x\), its class is retained with probability \(1/q\). Subtracting the loss above and dividing
by \(q\) gives marginal at least \((1-j\xi)S_j/n\) at layer \(j\), as claimed.
\end{proof}

\section{Edges at distinct roots and protected lists}\label{sec:completion}
The neighbors of a single color can be strongly correlated. To control
how many high-degree colors a fiber loses, we count ordered edges whose
roots are distinct colors in that fiber. The matching condition makes
a collision in a pivot box cost one free root label.

We use the variable form of the Lov\'asz local lemma. For events defined
by independent variables, join those sharing a variable. If \(\Pr(A)\le x_A\prod_{B\sim A}(1-x_B)\),
\(0\le x_A<1\), all events can be avoided. Indeed, induct on \(|S|\) to
bound \(\Pr(A\mid\text{all of }S\text{ absent})\) by \(x_A\) for \(A\notin S\).
Avoidance of the nonneighbors in \(S\) is independent of \(A\). Given their
absence, avoiding the neighbors \(B\in S\) costs a factor at least
\(\prod_{B\in S,\, B\sim A}(1-x_B)\) by induction, one neighbor at a time.
Division gives the bound, and multiplying gives positive probability of
avoiding all events. For maximum dependency degree \(d\ge1\), choosing
\(x_A=1/(d+1)\) gives the symmetric criterion \(\e(d+1)\max_A\Pr(A)\le1\).

\begin{proof}[Proof of Theorem~\ref{th:small}]
Use the notation of~\eqref{eq:degree} and take \(K\ge2^{18}\) an
absolute constant to be fixed. Choose \(r\) pivots independently and
uniformly with replacement. Set
\begin{equation}\label{eq:scales}
\begin{gathered}
 s=2^{\ceil{K(1+b+\log_2(2R)+\log_2(2+B))}},\quad
 r=\ceil{2^{22}R s^2},\quad \zeta=(2^{22}R)^{-1},\\
 P=s/n,\quad w=LP=s/R,\quad j=\ceil{\log_2(2^{16}R)},\quad
 d=\ceil{128MP}.
\end{gathered}
\end{equation}
We have \(R\le s^{1/K}\), \(r\le s^3\), \(r/\zeta\le s^5\),
\(w\ge2^{22}R\) and \(w\ge16j\). Also
\(\ln(6r+\log^* s+3)=O_B(1+b+\ln R)\). Increasing \(C_B\)
in~\eqref{eq:degree} gives~\eqref{eq:height}, so apply
Lemma~\ref{lem:separation}.

Fix the pivots and a base vertex \(v\) of degree \(a\).
Let \(F_j(v)\) count ordered tuples of \(j\) edges of \(H[Y]\) directed
out of distinct tokens of \(L(v)\). For \(a=0\) it is zero. Otherwise
the ordered target fibers \(w_1,\ldots,w_j\) can be chosen in at most
\(a^j\) ways, with repetitions. Given these fibers the target on edge
\(i\) is \(\pi_i(c_i)\), where \(c_i\in L(v)\) is its root and \(\pi_i\)
is the matching bijection. All \(2j\) tokens are distinct. A target is
outside \(L(v)\), targets in different fibers are distinct, and at a
repeated target fiber the same bijection acts on distinct roots.

If both ends of one edge lie in a common box, the tuple cannot survive.
Roots of different edges always have different box labels. The same holds
for targets in the same fiber. For all other collisions between different edges, the box label is the
pivot transport at a root and its composition with \(\pi_i\) at a target.
Both are bijective functions of the respective root. This covers root--target comparisons in either order and target--target
comparisons in different fibers. Equating the two labels determines one
root from the other. For fixed target fibers, there are at most
\(4r\binom j2 L^{j-1}\) such tuples. Separated tuples cost \(P^{2j}\),
and even a colliding tuple requires its \(2j\) distinct tokens in the
initial independent sample. Consequently, conditional on the pivots,
\begin{equation}\label{eq:moment}
 \E F_j(v)\le(LaP^2)^j
 \left[1+\frac{4r\binom j2}{L}(S_0/s)^{2j}\right]\le2(LaP^2)^j .
\end{equation}
Indeed \(X=S_0\ge s\), \(R,j\le X\), \(r\le X^3\), and
\(4rj^2R X^{2j}\le X^{2X+8}\le 2^{2^X}<n\). The middle inequality
uses \((2X+8)\log_2 X\le 3X^2\le2^X\).

If at least \(w/8\) roots have degree greater than \(d\) in \(H[Y]\),
their ordered selections give at least \((w/16)^j d^j\) edge tuples.
Thus the probability of losing this many roots to high degree is at most
\(2(16aP/d)^j\le2\cdot8^{-j}\). For the fiber width \(Z=|L(v)\cap Y|\),
the conditional bounds \((1-\zeta)w\le\E Z\le w\) and
\(\E[Z(Z-1)]\le w^2\) give \(\E[(Z-w)^2]\le w+2\zeta w^2\).
The probability of width below \(w/2\) is at most \(4/w+8\zeta\).

For an external edge \(xy\), its \(c_{xy}\) common neighbors lie in
distinct fibers. Pivoting at any of them gives \(x,y\) the same box label.
A surviving triangle must have all three pairs separated at every pivot.
Conditional on such pivots its retention probability is at most \(P^3\).
Counting it once at each edge and averaging over pivots yields
\begin{equation}\label{eq:triangles}
 \E\,\# K_3(H[Y])\le\frac{P^3}{3}\sum_{xy\in E(H)}
              c_{xy}(1-c_{xy}/n)^r\le\frac{Ls^3}{6r}.
\end{equation}
Here \(c(1-c/n)^r\le n/r\) and \(|E(H)|\le n^2L/2\).
Delete every triangle token and every token of original \(H[Y]\)-degree
greater than \(d\). At most three tokens are charged per triangle, so
the expected fraction of fibers losing at least \(w/8\) to triangles is
at most \(4s^2/r\). The expected fraction left with fewer than \(w/4\)
tokens is at most
\[
       4/w+8\zeta+2\cdot8^{-j}+4s^2/r<1/(1024R).
\]
Fix an outcome with \(m\le L/1024\) such exceptional fibers.

In every other fiber keep \(q=2\floor{w/8}\) tokens and put \(h=q/2\).
Choose an original label independently and uniformly in each exceptional
fiber. A bad event either specifies a conflicting pair of exceptional
choices or specifies an injection from \(h\) retained labels of one good
fiber to exceptional fibers, prescribing the label that hits each one.
Infeasible prescriptions are omitted. If \(h\) labels have been hit,
they have distinct hitters because one chosen token has at most one mate
in a fixed good fiber.

Give an event on \(i\) variables weight \(x_E=(2/L)^i\).
At any one variable there are at most \(mL\) pair prescriptions. For a
larger prescription choose the good fiber, its label hit by the given
variable, the other \(h-1\) labels and their hitters. The sum of weights
of all events using that variable is at most
\begin{equation}\label{eq:atomic}
 4m/L+2Rq\binom{q-1}{h-1}(2m/L)^{h-1}<1/2 .
\end{equation}
The second term is at most \(2Rq\,2^q512^{1-q/2}<1/4\), since
\(q\ge32+4\log_2 R\). At each variable the product of \(1-x_F\)
is therefore at least \(1/2\). Multiplying over the \(i\) variables
counts any shared factors repeatedly. The product over the distinct
dependent events other than \(E\) is thus at least \(2^{-i}\).
The asymmetric Lov\'asz local lemma applies, since
\(\Pr(E)=L^{-i}\le x_E2^{-i}\). When \(m=0\) the good lists are already
protected.

The compatible exceptional choices leave at least \(\floor{w/8}\ge w/9\)
labels per good fiber. The external cover on these labels has independent
fibers, is \(K_3\)-free and has maximum degree \emph{at most} \(d\).
Anderson, Bernshteyn and Dhawan~\cite[Corollary 1.13]{abd} allow any
upper degree bound \(d\) above an absolute threshold for \(F=K_3\)
and accuracy parameter one. Their required list size is \(5d/\ln d\).
Here \(128bw\le d\le129bw\), \(\ln d\ge\ln w\ge(\ln s)/2\),
and \(\ln s\ge Kb\ln2\). Thus \(5d/\ln d\le w/9\).
An absolute increase in \(K\) puts \(d\ge128s^{1-1/K}\) above their
threshold. Their section extends the chosen exceptional labels and
proves~\eqref{eq:degree}. Finally take \(M=n\) and
\(L=\ceil{C'_B n/u(n)}\). For large \(n\), \(b=R\le u(n)/C'_B\)
and \(R\ge2\), so a sufficiently large \(C'_B\) gives~\eqref{eq:degree}.
The trivial bound absorbs bounded orders.
\end{proof}

\section{Packing a witness at several minor orders}\label{sec:transfer}
Write \(D=D(T)\). Separator extension retains a large correspondence
chromatic number on a highly connected induced subgraph. The basic transfer and its extension lemma appear as Theorem~1.1(c) and Lemma~2.1
of~\cite{reduction}. We recall the extension argument because the loss
of colors on a separator enters both transfers below. A graph is
\(k\)-connected if it has more than \(k\) vertices and remains connected
after deletion of fewer than \(k\) vertices.

\begin{lemma}[Separator extension]\label{lem:separator}
Let \(m,k\ge1\) be integers and \(c=\ceil{k/2}-1\). If every induced
\(k\)-connected subgraph of \(G\) is \(m\)-DP-colorable, fold
\(q\ge\max(4k-1,m+2k+c)\) suffices for \(G\). In particular fold \(m+4k\)
suffices. If \(z=\DP(G)\ge4k\), some induced \(k\)-connected \(J\) has
\(\DP(J)\ge z-2k-c>z-5k/2\).
\end{lemma}
\begin{proof}
Prescribe a proper section on \(A\) and ban \(b_v<k\) entries at each
free vertex. Induct on the order under the budget
\(k|A|+\sum b_v\le2k^2\). At order at most \(2k\) a greedy step excludes at most \(2k-1+k-1<q\) entries.

If \(G\) is \(k\)-connected, write \(t=2k-|A|\) and list the free vertices
by decreasing \(b_i\), followed by zeros. Some prefix of length
\(j\le t+c\) has \(j+b_{j+1}\le t+c\). A shorter whole list works.
Otherwise failure for \(j=0,\ldots,t+c\) gives
\[
 kt\ge\sum b_i\ge (t+c+1)(t+c+2)/2>(t+k/2)^2/2\ge kt.
\]
Color this prefix greedily, excluding at most \(|A|+j-1+k-1<q\) entries
per vertex. Each remaining fiber has at least \(q-|A|-j-b_{j+1}\ge m\)
entries. Use \(m\)-DP-colorability of \(G\), hence of the induced suffix.

Otherwise choose a separator \(Z\) of size less than \(k\) with interiors
\(X,Y\) nonempty and nonadjacent. Let \(Y\) have the lighter charge, at most
\(k^2\). In \(X\cup Z\) add to the bans at each free vertex of \(Z\) the
mates of prescriptions in \(A\cap Y\). Their total cost is at most
\(|Z|\,|A\cap Y|\), paid by the deleted prescriptions. Each ban set has
size at most \(2k-1\), since \(|A\cap Y|\le k\). Promote every vertex
with at least \(k\) bans to a prescription at cost \(k\).
There are at most \(2k\) prescriptions in total. When assigning a promoted
vertex, its bans and the other assigned or original first-side labels
exclude at most \(4k-2<q\) entries. Induction colors \(X\cup Z\).
Prescribe its section on \(Z\) together with \(A\cap Y\) on the other side.
These agree with all constraints, and the charge is at most
\(k|Z|+k^2\le2k^2\). A second application of induction gives the extension.
With no prescriptions or bans this proves the fold bound. Taking
\(q=z-1\) and \(m=q-2k-c\ge1\) gives the last assertion.
\end{proof}

In a single-scale packing one pays the largest piece size even for a
piece that supplies only a small minor. We instead sort pieces by the
minor order they can still supply after a small deletion. A type supplying
order \(b\) needs only \(O((T/b)^2)\) pieces to build a \(K_T\) model.
This square cancels the quadratic dependence of the piece size on its
minor scale.

\begin{proposition}[Order of a connected witness]\label{prop:packing}
For every \(\epsilon>0\) there are \(c_\epsilon,C_\epsilon>0\) such that
for all sufficiently large \(T\), if \(p\ge2\),
\(p^{4+\epsilon}\le c_\epsilon\sqrt{\ln T}\), \(h(J)<T\), and
\(\kappa(J)\ge D/p\), then
\[
                         |V(J)|\le C_\epsilon Dp^{3+\epsilon}.
\]
\end{proposition}
\begin{proof}
Write \(d_*=D/p\), and \(\rho(F)=|E(F)|/|V(F)|\) for a nonempty graph.
We use three published structural facts.
\begin{itemize}[leftmargin=*,itemsep=2pt,topsep=3pt]
\item At target density \(d\), a graph of density \(\rho\ge C_\xi\)
has a minor of density \(d\) or more, or a subgraph of order at most
\(C_\xi d(d/\rho)^{1+\xi}\) and density at least
\(\rho/[C_\xi(d/\rho)^\xi]\)~\cite[Theorems 2.2 and 2.3]{np}.
A minor of density \(30t\sqrt{\ln t}\) contains a \(K_t\) minor.
Mader's connectivity bound gives a subgraph of connectivity at least
half the density~\cite[Lemma 3.1]{nps}.
\item Disjoint nonempty terminal groups of total size \(s\) extend to
disjoint connected subgraphs when connectivity is at least \(C_0s\)
\cite[Theorem 3.4]{nps}, by the linkage theorems
of Bollob\'as and Thomason~\cite{bt} and Thomas and Wollan~\cite{tw}.
We also need a rooted clique in an \(a\)-connected graph with a
\(K_{3a}\) minor, \(a\ge2\). Apply the branch-set lemma of
Bollob\'as and Thomason~\cite[Lemma 2]{bt}, as stated in
\cite[Lemma 3.3]{nps}, to \(3a\) pairwise adjacent branches and \(a\)
specified roots. It gives \(3a-\floor{a/2}\) disjoint connected sets.
The first \(a\) contain the respective roots and each touches every
one of the remaining sets. Adjoin a different remaining set to each
rooted set. These \(a\) enlarged branches give a rooted \(K_a\) model.
\item Every bipartite subgraph on parts \(S,U\) in a \(K_T\)-minor-free
graph satisfies the asymmetric density bound~\cite[Theorem 3.2]{np}
\begin{equation}\label{eq:cut}
           e(S,U)\le C_1D\sqrt{|S||U|}+(T-2)(|S|+|U|).
\end{equation}
\end{itemize}

\emph{Finding one piece.}
Choose an integer \(m\ge1\) and \(0<\delta<1/8\) so that
\(\delta+\max(2/m,2\delta)<\epsilon\) and \(4\delta<\epsilon\).
Take \(\xi>0\) so small that
\(\alpha_{m+1}\le\delta\), where \(\alpha_i=(1+\xi)^i-1\).
Implicit constants in this proof may depend on \(m,\delta,\xi\).
Let \(t_i=\ceil{T p^{-i/m}}\), \(0\le i\le m\).
Start in any subgraph of density at least \(d_*/4\). At stage \(i\)
the current graph excludes \(K_{t_i}\) and has density
\(\rho\ge c_i d_*p^{-\alpha_i}\), initially with \(c_0=1/4\).
These densities tend to infinity uniformly in the stated range.
Apply the increment at \(d_i=30t_i\sqrt{\ln t_i}\). Its ratio satisfies
\(d_i/\rho=O(p^{1+\alpha_i}t_i/T)\) and the dense minor alternative
is excluded. Taking a connected subgraph by Mader's bound produces a
piece \(P_i\), of order \(N_i\), with a guaranteed integer connectivity
\(\kappa_i\gg d_*p^{-\alpha_{i+1}}\) and
\begin{equation}\label{eq:piece}
 N_i=O\!\left(Dp^{(1+\alpha_i)(1+\xi)}(t_i/T)^{2+\xi}\right)
     =O\!\left(Dp^{1+\delta}(t_i/T)^2\right).
\end{equation}
Indeed the density lower bound loses at most the factor
\(O(p^{(1+\alpha_i)\xi})\), since \(t_i\le T\), and
\(\alpha_i+(1+\alpha_i)\xi=\alpha_{i+1}\).
We may take floors in the connectivity bound.

At \(i<m\), stop if deleting any set of at most \(\kappa_i/4\) vertices
of \(P_i\) leaves a \(K_{t_{i+1}}\) minor. Otherwise choose a failing
set. The remainder excludes \(K_{t_{i+1}}\) and has minimum degree
at least \(3\kappa_i/4\), hence density at least \(3\kappa_i/8\).
This starts the next stage. At \(i=m\) stop unconditionally. Since
\(3\kappa_m/8\gg Dp^{-1-\delta}\), the density bound gives a minor of
order \(b_m=\floor{cT p^{-1-\delta}}\) even after such a deletion,
for a sufficiently small fixed \(c>0\). We call the stopping index the
type, and set \(b_i=t_{i+1}\) for \(i<m\). Every resulting piece of type
\(i\) retains a \(K_{b_i}\) minor after at most \(\kappa_i/4\) deletions.

\emph{Linking pieces of the same type.}
Repeat the search in the remaining graph, deleting only the final piece
of each search, until no subgraph of density at least \(d_*/4\) remains.
Fix a type \(i\), put \(b=b_i\), and set
\[
             y=\ceil{16T/b},\qquad x=\ceil{T/y},\qquad P=xy(y-1).
\]
All \(b_i\) tend to infinity uniformly, so \(x\le b/16+1\) gives \(6x\le b\). Also \(xy\ge T\) and
\(P=O(Tp^{1+\delta})\). Suppose there are \(\binom y2+1\) pieces of
this type. Designate a hub and one piece for each pair of \(y\) groups.
In each pair piece choose \(x\) starts for each of its two groups, indexed
by a position \(1,\ldots,x\). Connect the \(P\) starts to distinct hub
vertices by disjoint paths in \(J\), using the linkage bound on
\(2P\) terminals. Here \(2C_0P/d_*=O(p^{2+\delta}/\sqrt{\ln T})\), and the hub has more than \(P\) vertices by the budget below. On each
path stop at first hub entry and trim its start to the last visit to its
designated piece before that entry. Call this new start its root.

In a pair piece reserve the \(2x\) roots. For every other path visiting
this piece, prescribe its first and last vertex there as a pair, allowing
a singleton. All these ends and roots are distinct except for the two
ends of a singleton. Route the visiting pairs first. With fewer than
\(\kappa_i/2\) vertices forbidden, two remaining vertices of \(P_i\)
can be joined on at most \(3+2N_i/\kappa_i\) vertices, since each
intermediate distance layer separates the ends and has at least \(\kappa_i/2\) vertices.
Avoid all roots, ends of other pairs and previously routed vertices.
Including the terminal budget for linkage, the total charge is at most
\[
 2x+2(C_0+1)P+P(3+2N_i/\kappa_i)
       =O(Tp^{3+3\delta})\le\kappa_i/4.
\]
Indeed \(N_i/\kappa_i=O(p^{2+2\delta})\),
\(\kappa_i\gg Dp^{-1-\delta}\), and
\(p^{4+4\delta}\le c_\epsilon\sqrt{\ln T}\). Take \(c_\epsilon\)
small enough. This also guarantees enough hub vertices and connectivity
for both uses of linkage.

Delete the visiting routes from this piece. The remainder has connectivity
at least \(3\kappa_i/4\ge2x\) and still has a \(K_b\) minor. Apply the
rooted construction above with \(a=2x\), using \(b\ge6x\). Replace each visitor's
entire first-to-last segment by its new route. Its retained prefix and
suffix miss this piece. The paths with roots here meet it only at their
roots. Process the next piece using the paths as they now stand. Every replacement preserves
the start and hub end of each path and adds vertices only inside the current piece. It may
erase an earlier visit elsewhere. In a piece already processed, every fixed local branch is
disjoint from the visiting routes and meets its assigned path at its designated root. The
replacement keeps that root and adds no vertex to this earlier piece, so the fixed branches
and their adjacencies can be used at the end.

Inside the hub join the ends for each common group and position, with
all these connected sets disjoint, using at most \(P\) terminals.
Attach each path and its rooted branch to the corresponding set.
Positions in different groups touch in their common pair piece, and
positions in the same group touch in any incident pair piece. This is
a clique model on \(xy\ge T\) disjoint branches, a contradiction.
There are therefore at most \(\binom y2=O((T/b_i)^2)\) pieces of type \(i\).

\emph{The remaining vertices.}
Let \(S\) be the union of the selected pieces. By~\eqref{eq:piece}, type
\(i\) contributes at most \(O(Dp^{1+\delta}(t_i/b_i)^2)\) vertices.
Integer ceilings give \(t_i/b_i=O(p^{1/m})\) for \(i<m\), and the last
ratio is \(O(p^\delta)\). Hence
\[
          |S|=O(Dp^{1+\delta+\max(2/m,2\delta)}).
\]
For \(U=V(J)\setminus S\ne\varnothing\), the stopping rule and minimum
degree give \(e(S,U)\ge d_*|U|/2\). If \(|U|\ge |S|\), the additive term
in~\eqref{eq:cut} is at most \(2T|U|\le d_*|U|/4\) for large \(T\).
Squaring the remaining estimate gives
\(|U|\le16C_1^2p^2|S|\). The case \(|U|<|S|\) costs less.
This proves the asserted order.
\end{proof}

\subsection*{Two transfers}
Along \(p\to\infty\) with \(p^{4+\sigma}\le\sqrt{\ln T}\) for fixed
\(\sigma>0\), the witness order is at most \(Dp^{3+o(1)}\).
Indeed, applying Proposition~\ref{prop:packing} with any fixed exponent
smaller than \(\sigma\) gives \(O_\epsilon(Dp^{3+\epsilon})\) for every
\(\epsilon>0\). The constants depend on the exponent used in the
published density increment.

\begin{proposition}[Transfer from a small-order saving]\label{prop:transfer}
Let \(C,K>0\) be fixed and \(f\) nondecreasing, with
\(1\le f(T)\le\sqrt{\ln T}\) for all large \(T\). Suppose
\(\DP(J)\le KD(T)/f(T)\) for \(h(J)<T,\ |V(J)|\le CD(T)\).
Then for every fixed \(\eta>0\), all graphs \(G\) with \(h(G)<T\)
satisfy \(\DP(G)=O_{C,K,\eta}(D(T)/f(T)^{1/(4+\eta)})\).
\end{proposition}
\begin{proof}
Set \(p=f(T)^{1/(4+\eta)}\) and \(k=\ceil{D/p}\). Bounded \(p\) is
covered by degeneracy. For any fixed \(0<\epsilon<\eta\) we have
\(p^{4+\epsilon}=o(f(T))\) as \(p\to\infty\).
If \(z=\DP(G)\ge8k\), Lemma~\ref{lem:separator} gives an induced
\(k\)-connected \(J\) with \(\DP(J)>5k\). By
Proposition~\ref{prop:packing}, \(|V(J)|\le H D\) for
\(H=\max(1,C_\epsilon p^{3+\epsilon})\).
Increase the excluded order to \(T'=\ceil{\max(1,1/C)HT}\).
Then \(h(J)<T'\) and \(|V(J)|\le CD(T')\). Since \(H\) is at most
a fixed power of \(\ln T\), \(D(T')=O_C(HD)\). The hypothesis and
monotonicity of \(f\) give \(\DP(J)=O_{C,K}(HD/f(T))=o(D/p)\)
as \(p\to\infty\), a contradiction. Thus \(z<8k\) for large \(p\).
\end{proof}
Under the additional hypothesis of a linear bound \(O(T)\) on the small-order class, take
\(f(T)=\sqrt{\ln T}\). The exponent of \(\ln T\) in the conclusion is then
\(1/2-1/(2(4+\eta))\), which tends to \(3/8\) as \(\eta\downarrow0\).
Thus every \(3/8+\gamma\), \(\gamma>0\), is admissible, improving the \(5/12+\gamma\)
from the transfer in~\cite[Theorem 1.1]{reduction}. For Theorem~\ref{th:global} we instead
use the unconditional, degree-sensitive bound of Theorem~\ref{th:small}.

\begin{proof}[Proof of Theorem~\ref{th:global}]
Set \(p=u(T)^{1/(3+\eta)}\), \(k=\ceil{D/p}\), and choose
\(0<\epsilon<\min(1,\eta)\).
Every fixed power of \(u(T)\) is \(o(\sqrt{\ln T})\).
Under \(z\ge8k\) use the same connected witness with \(\DP(J)>5k\).
Apply Proposition~\ref{prop:packing} before adding isolated vertices to
bring its order to \(N=\max(|V(J)|,\ceil D)\). Then
\(N=O_\epsilon(Dp^{3+\epsilon})\) and \(T\le N\le T^2\) eventually.

In any cover of this padded graph of fold \(2k\), greedily precolor the
\(k\) highest-degree vertices \(A\). Their choices cost at most \(k\)
colors per remaining fiber. Every later original degree is at most
the mean of the degrees in \(A\), hence at most
\begin{equation}\label{eq:quantile}
 \frac{2e(A)+e(A,V\setminus A)}k
       \le k+C_1D\sqrt{N/k}+TN/k
\end{equation}
by~\eqref{eq:cut}. Delete \(A\), trim the available fibers to \(L=k\)
and restore order \(N\) with isolates. Choose the ceiling of the right
side of~\eqref{eq:quantile} as the degree bound \(M\), capped at \(N\).
With \(R=N/k\) we obtain
\[
 R=O_\epsilon(p^{4+\epsilon}),\qquad
 \frac Mk\le 2+C_1p\sqrt R+\frac{pR}{\sqrt{\ln T}}
           =O_\epsilon(p^{3+\epsilon/2}).
\]
Here \(R\ge2\) eventually and \(R\le\ln T\). The small-order minor
condition holds with \(B=2\), since \(N\ge D\), \(\ln N\le2\ln T\).
Since \(3+\epsilon/2<3+\eta\), we have \(p^{3+\epsilon/2}=o(u(T))\) and hence
\(1+M/k+\ln R=o(u(T))\). Monotonicity gives \(u(N)\ge u(T)\).
If \(M<k\) use greedy coloring. Otherwise \eqref{eq:degree} applies with \(L=k\)
and gives a proper section on the remaining fibers. This extends
the precoloring in every \(2k\)-cover, contradicting \(\DP(J)>5k\).
Degeneracy gives the bound for the remaining finite range of \(T\).
\end{proof}

\section{Independent-set entropy in a color neighborhood}\label{sec:entropy}
For a graph \(F\) write \(i(F)\) for the number of independent sets,
including the empty set. For \(x\in L(v)\) put
\(D_x=N_H(x)\setminus L(v)\). These sets are disjoint as \(x\) ranges
over one fiber, and each meets any other fiber at most once. The count
\(i(H[U])\) measures how many choices remain when a partial section
outside \(D_x\) blocks all but \(U\). This suggests a local hypothesis
that also makes sense when the host itself contains large cliques.

\begin{theorem}[Local independent-set entropy]\label{th:entropy}
For every \(\eta>0\) there is \(C_\eta\) with the following property.
Let \(H\) be a cover on an \(n\)-vertex host \(J\). Suppose for every
token \(x\) and every \(U\subseteq D_x\) with \(|U|\ge \exp(\sqrt{\ln n})\),
\begin{equation}\label{eq:entropy}
                     \ln i(H[U])\ge\eta(\ln |U|)^2 .
\end{equation}
If every fiber has at least \(C_\eta n/\sqrt{\ln n}\) tokens, then
\(H\) admits a proper section.
\end{theorem}
The following deduction identifies the precise instance of the criterion of
Dvo\v{r}\'ak and Yepremyan~\cite[Theorem 2.2]{dy}. A direct proof, using only a random
partial section and the local lemma, is given in Appendix~\ref{app:entropy}.
\begin{proof}
Let \(c=\min(1/32,\eta/8)\), \(b=\floor{c\sqrt{\ln n}}\), and
\(\Sigma_b(s)=\sum_{0\le j\le b}\binom{s}{j}\le(s+1)^b\).
Choose \(n\) large. In their theorem take the function
\(b(\Delta)=\floor{c\sqrt{\ln\Delta}}\), which is \(\Delta^{o(1)}\).
Its required fold \(\ell(n)=O_\eta(n/\sqrt{\ln n})\) is within the available fold
for sufficiently large \(C_\eta\). Trim every fiber to \(\ell(n)\). Adjoin a disjoint
\(K_{1,n}\) with the same fold and identity matchings, so that both the host and its external
cover have maximum degree exactly \(n\). The new color neighborhoods are independent.

Let \(F\) be any subgraph of a color neighborhood with \(s\) vertices. If
\(s<\exp(\sqrt{\ln n})\), then \(\ln\Sigma_b(s)\le2c\ln n<(\ln n)/3\), so \(F\)
falls below their threshold \(\Sigma_b(s)>n^{1/3}\).
For \(s\ge\exp(\sqrt{\ln n})\),
\(\ln\Sigma_b(s)\le2c(\ln s)^2\le(\eta/4)(\ln s)^2\).
On an original neighborhood, \eqref{eq:entropy} therefore gives \(i(F)\ge2\Sigma_b(s)\)
for large \(n\), since deleting edges can only increase the number of independent sets.
On a star neighborhood the same inequality follows from \(i(F)=2^s\).
Thus the padded assignment is \(b\)-IS-rich in the sense of~\cite{dy}. Their theorem
gives a section, which restricts to the original host. Enlarging \(C_\eta\) and using
greedy coloring covers the bounded values of \(n\).
\end{proof}

Call a clique of tokens in distinct fibers a \emph{coherent matching
clique} if the edge matchings pair every two of its tokens. A clique in
\(D_x\) together with \(x\) is such a clique. Different colors of the
same fiber can belong to different coherent cliques.

\begin{corollary}[Growing cliques and necessary coherence]\label{cor:clique}
Fix \(D>0\). A cover on \(n\) vertices admits a proper section if
each fiber contains at least \(C_Dn/\sqrt{\ln n}\) colors \(x\) with
\(\omega(H[D_x])\le D\sqrt{\ln n}\). In particular every \(n\)-vertex
host \(J\) with \(\omega(J)\le D\sqrt{\ln n}\) satisfies
\(\DP(J)=O_D(n/\sqrt{\ln n})\).

Along any sequence of uncolorable \(k\)-fold covers with
\(k/(n/\sqrt{\ln n})\to\infty\), one can select a fiber in each cover
in which all but \(o(k)\) colors each belong to a coherent matching clique
of size \(\omega(\sqrt{\ln n})\).
\end{corollary}
\begin{proof}
Keep the indicated colors. For \(U\subseteq D_x\) with
\(s=|U|\ge\exp(\sqrt{\ln n})\), let \(b=\floor{\sqrt s}\),
\(j=\floor{\log_2 b}\), and \(p=\floor{D\sqrt{\ln n}}\).
For large \(n\), \(p\le 3D\ln b\le Aj\) with \(A=\max(1,\ceil{3D})\).
Put \(K=16(A+1)\), \(t=\floor{j/K}\). Every \(b\)-subset contains
an independent \(t\)-set. Indeed the elementary Ramsey recursion
\(R(m,t)\le R(m-1,t)+R(m,t-1)\), obtained by splitting at a vertex
into neighbors and nonneighbors, gives
\[
 R(p+1,t)\le\binom{p+t}{t}\le [\e(p+t)/t]^t
       \le [3(2KA+1)]^{j/K}\le 2^{j/2}<b .
\]
Here eventually \(t\ge j/(2K)\), and \(3(2KA+1)\le K^3\le 2^{K/2}\).
There is no clique of order \(p+1\). Counting pairs consisting of a
\(b\)-set and one of its independent \(t\)-subsets gives
\begin{equation}\label{eq:ramsey-count}
             i(H[U])\ge\binom{s}{b}\big/\binom{s-t}{b-t}
                      \ge (s/b)^t .
\end{equation}
Since \(t\gg_D\ln s\) and \(s/b\ge\sqrt s\), this is~\eqref{eq:entropy}
for some \(\eta_D>0\). Apply Theorem~\ref{th:entropy}. Projection of a
clique in \(D_x\) gives a host clique, proving the all-covers assertion.

For each fixed integer \(m\ge1\), an uncolorable cover must have some
fiber with fewer than \(C_m n/\sqrt{\ln n}\) colors satisfying the
clique bound with \(D=m\). Along the sequence choose \(m=m(n)\to\infty\)
slowly enough that \(m C_m n/\sqrt{\ln n}\le k\), enlarging \(C_m\)
to cover bounded orders. Then fewer than \(k/m=o(k)\) colors in the
selected fiber satisfy that bound. Every other color belongs to a
coherent clique of size greater than \(m\sqrt{\ln n}\).
\end{proof}

Bonamy, Kelly, Nelson and Postle~\cite{bknp} bound the correspondence chromatic number in terms
of the host maximum degree and clique number. With \(\Delta=\Theta(n)\) and
\(\omega=\Theta(\sqrt{\ln n})\), their bound is \(O(n\sqrt{\ln\ln n/\ln n})\).
Corollary~\ref{cor:clique} gives \(O_D(n/\sqrt{\ln n})\) throughout this range and
also applies when only the relevant color neighborhoods have small clique number.

\begin{corollary}[Hereditary missing-edge density]\label{cor:holes}
Fix \(0<\rho\le1\). Suppose that in every open neighborhood of an
\(n\)-vertex host \(J\), each set of size \(h\ge\exp(\sqrt{\ln n}/4)\)
misses at least \(\rho\binom h2\) edges. Then
\(\DP(J)=O_\rho(n/\sqrt{\ln n})\).
\end{corollary}
This is also the case \(d=n\), \(M=\ceil{\exp(\sqrt{\ln n}/4)}\), \(\delta=\rho\)
of Peng and Wu~\cite[Theorem 1.3]{reduction}. Their bound is
\[
 O\!\left(1+d\min\left\{1,\sqrt{\frac{\ln(4/\delta)}{\ln(2+d/M)}}\right\}\right).
\]
Here \(\ln(2+n/M)\sim\ln n\). The following argument derives the same estimate
within the local entropy criterion.
\begin{proof}
Projection of \(U\subseteq D_x\) is injective and every missing host edge
is missing in the cover. Take \(s,b\) as in Corollary~\ref{cor:clique}.
Starting from any \(b\)-subset, while its current size \(j\) exceeds
the threshold, select a vertex with at least \(\rho(j-1)\) nonneighbors
and restrict to them. Each step retains at least
a \(\rho/2\) fraction. Since
\(\ln b-\sqrt{\ln n}/4\ge(\ln s)/4-\ln 2\), this gives
\(t\gg_\rho\ln s\) pairwise independent tokens before the threshold is
reached. Now~\eqref{eq:ramsey-count} and Theorem~\ref{th:entropy} apply.
\end{proof}

\section{Missing edges at fixed scales}\label{sec:fixed}
\begin{theorem}[Fixed-scale hosts]\label{th:fixed}
Let \(\mathcal G\) be a family of graphs. Suppose that for every
\(0<a\le1\) there are \(\delta(a)>0\) and \(n_0(a)\) such that if
\(J\in\mathcal G\) has order \(n\ge n_0(a)\), then every
\(S\subseteq V(J)\) of size at least \(an\) misses at least
\(\delta(a)\binom{|S|}{2}\) edges. Then \(\DP(J)=o(n)\) uniformly over
\(\mathcal G\). There are families with this conclusion in which even the
missing fraction of the whole graph tends to zero.
\end{theorem}
\begin{proof}
Decrease \(\delta(a)\) to at most one. Define
\[
 c_1(a)=a,\qquad a'=a\delta(a)/4,\qquad
                   c_{i+1}(a)=\frac{a'c_i(a')}{i+1}.
\]
We claim at least \(c_i(a)n^i\) independent \(i\)-sets in every domain
of size at least \(an\), after an onset order depending on \(a,i\).
For the step require \(n\ge\max(n_0(a),2/a)\) and the child onset for
\((a',i)\). In a domain of size \(h\ge an\) the mean missing degree is at
least \(\delta(a)(h-1)\ge\delta(a)h/2\). At least \(\delta(a)h/4\)
vertices have missing degree at least \(\delta(a)h/4\), by bounding the
other degrees by this threshold and all degrees by \(h\).
There are thus at least \(a'n\) possible roots, each with \(a'n\) or more
other nonneighbors in the domain. The induction counts extensions at the
same ambient order \(n\). Each resulting set has at most \(i+1\) possible
roots, proving the recursion.

Fix an integer \(R_0\ge3\) and take \(L=\ceil{n/R_0}\), \(M=n\).
In~\eqref{eq:scales} use \(R_0\) as an upper bound on both \(R=n/L\)
and \(b=M/L\), with the \(B\)-term omitted. These parameters are fixed
as \(n\to\infty\). For each pivot layer choose its integer \(q\) backwards
large enough for~\eqref{eq:budget}, using \(A=1/c_{b_0}(a)\) and the
onset order just proved in place of Proposition~\ref{prop:super}.
Only finitely many \(a,b_0\) occur. All required order bounds, including
\(n> E^{(2)}(S_0)\), therefore hold eventually, uniformly over
\(\mathcal G\). The proof of Lemma~\ref{lem:separation} then gives the
same retention estimates. With \(w=Ls/n\), the proof of
Theorem~\ref{th:small} from~\eqref{eq:moment} onwards gives
\(\DP(J)\le\ceil{n/R_0}\). Taking \(R_0\) arbitrarily large proves
uniform sublinearity.

For the last assertion, fix \(j\). In a complete \(j\)-partite graph, a
set of size \(h\) with part loads \(h_i\) misses
\(\sum_i\binom{h_i}{2}\) edges. Since \(\sum h_i^2\ge h^2/j\), its
missing fraction is at least \((h/j-1)/(h-1)\ge1/(2j)\) for \(h\ge2j\).
The theorem applies for each fixed \(j\). Choose increasing multiples
\(n_j\) of \(j\) so large that the balanced complete \(j\)-partite graph at
that order has \(\DP\le n_j/j\). Its missing fraction is
\((n_j/j-1)/(n_j-1)\le1/j\). On this diagonal the DP ratio tends to zero
and no fixed positive missing density works at \(a=1\).
\end{proof}

\section{What the bounds leave open}\label{sec:limits}
At the witness order \(n=\Theta(T\sqrt{\ln T})\), the scale
\(n/\sqrt{\ln n}\) is linear in \(T\). Corollary~\ref{cor:clique}
identifies a necessary feature of a superlinear obstruction at this order.
It gives no alignment between the coherent cliques belonging to
different colors. Even on \(C_4\), take three identity matchings and
the full \(k\)-cycle \(i\mapsto i+1\bmod k\) on the fourth edge.
A palette label invariant on every matched pair must be constant on
the entire starting fiber, since this cycle is transitive.

\paragraph{The single-scale pivot budget.}
Consider an argument that pays a universal number \(Q(S)\) of classes
to color an ordinary sample of order \(S\) at each successive pivot,
then keeps one class. Such a budget must allow \(Q(S)\gg S/\ln S\).
Indeed an independent uniform \(S\)-set in \(G(n,1/2)\) induces
\(G(S,1/2)\), and the expected number of independent
\(\ceil{3\log_2 S}\)-sets tends to zero. These hosts satisfy the
small-order minor condition with high probability for an absolute \(B\).
For \(t=\ceil{10n/\sqrt{\ln n}}\), at least \(\floor{t/2}\) of any \(t\)
branch sets have size at most \(2n/t\). Adjacencies between different
pairs of these sets use disjoint edge trials, so
\[
 \Pr(h(G(n,1/2))\ge t)
 \le(t+1)^n\exp\!\left[-\binom{\floor{t/2}}2\,2^{-(2n/t)^2}\right]=o(1).
\]
The two high-probability conclusions hold jointly. A step paying the
universal budget therefore guarantees at most \(g(S)=C\ln(\e S)\)
as its next scale \(S/Q(S)\). Since \(g(g(S))\le\log_2 S\) for large
\(S\), at most \(O(1+\log^*n)\) such layers can leave a large final scale.

For the numerical certificate in~\eqref{eq:triangles}, with \(M=n\),
the degree parameter is of order \(s\) and the available width is of
order \(s/R\). Paying for triangle deletions with \(4s^2/r\) forces
\(r\gg s^2\) even for a fixed fraction of lost fibers. Certifying
the required list size \(5d/\ln d\) forces \(R=O(\ln s)\).
Together these budgets allow at most \(R=O(\ln(2+r))=O(u(n))\).
Theorem~\ref{th:small} attains this order for this certificate. The raw ratio of the sides of a cut can be of order \(p^2\).
Indeed the bipartite construction in the proof of~\cite[Corollary 5.4]{np}
has side sizes of orders \(k\) and \(D^2/k\) at connectivity \(k=D/p\)
in its applicable range. Whether the \emph{selected
union of pieces} can force that loss, and the optimal global coloring
exponent, remain open. In particular these estimates leave open a linear
proper correspondence bound in \(T\).

\paragraph{Random covers.}
Bernshteyn, Dominik, Kaul and Mudrock~\cite[Theorem 1.3]{bdkm} prove that
for \(0<\epsilon<1/2\) and sufficiently large order \(n\), a uniform
random cover of a graph of degeneracy \(d\ge(\ln n)^{2/\epsilon}\) is
colorable with probability at least \(1-\epsilon\) at fold
\(k\ge(1+\epsilon)d/\ln d\). In particular, when \(n\le d^C\) for fixed
\(C\) and \(d\to\infty\), any fixed leading constant greater than one
gives probability tending to one. A fixed obstruction is a different
quantifier. For example, among the sixteen perfect two-fold covers of a
four-cycle with named colors, eight have two sections and eight have none.

\subsection*{Finite verification}
Table~\ref{tab:checks} records the finite checks. For example, on a two-fold cover of
\(K_3\) there are seven named partial matchings per edge, hence \(7^3=343\) covers.
The program enumerates these covers and checks the conditional law of a partial section
and the degrees left after exposure. The asymptotic estimates are proved in the text.

\begin{table}[!ht]
\centering\small
\caption{Exact finite checks for the coloring and witness arguments.}\label{tab:checks}
\smallskip
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.251\linewidth}%
                    >{\raggedright\arraybackslash}p{.708\linewidth}@{}}
\toprule
Check & Enumeration or comparison \\ \midrule
Minor density & 27 threshold triples and 12 clique models.\\
Containers & 110 graph-rank pairs and 4690 implicit encodings.\\
Block contraction & 2048 five-vertex packing trials.\\
Pivot triangles & 1119 triangles in 100 mixed covers.\\
Distinct roots & 324 conditional edge moments and 12 pivot-averaged triangle counts.\\
Protection of lists & 250 fiber-assignment tests and 1023 rational load bounds.\\
Separator extension & 1376 instances, including 63 promotions.\\
Piece packing & 15 linked models and 4160 distance bounds.\\
Degree and transfer & 4096 ranked cuts and 97 inversion pairs.\\
Ramsey and entropy & 24 Ramsey thresholds and 50176 independent-set incidence counts.\\
Partial sections & 343 covers, 10938 conditioned neighborhoods and 4096 adaptive sweeps.\\
Fixed-scale hosts & 2112 extension counts and 333 multipartite profiles.\\
Cycle transport & 508 binary palettes under a full-cycle shift.\\
\bottomrule
\end{tabular}
\end{table}

\appendix
\section{A direct proof of the local entropy criterion}\label{app:entropy}
We prove Theorem~\ref{th:entropy} without a correspondence-coloring criterion from the literature.
A uniform partial section gives two possible ways for a color to help its fiber. Its eligible
neighborhood admits either few independent sets, giving the empty choice appreciable probability,
or many, in which case a typical choice occupies several neighboring fibers. Since only \(n-1\)
other fibers can be occupied, the second alternative cannot persist for too many colors.

\begin{proof}[Proof of Theorem~\ref{th:entropy}]
Put \(t=\ln n\). As~\eqref{eq:entropy} is hereditary, we can trim
the lists to \(k=\ceil{C_\eta n/\sqrt t}\). We may take \(n\)
large and \(k\le n\), by greedy coloring and an increase in \(C_\eta\).
Let \(a=\min(1/32,\eta/8)\) and \(r=\floor{a\sqrt t}\).
For \(U\subseteq D_x\), write \(s=|U|\), \(Z=i(H[U])\).
If \(Z>n^{1/4}\), at least half its independent sets have size at least
\(r\). Indeed there are at most \((s+1)^r\) smaller sets.
For \(s<\exp(\sqrt t)\) their logarithmic count is at most
\(2at<(\ln Z)/2\). For larger \(s\) it is at most
\(2a(\ln s)^2\le(\ln Z)/2\) by~\eqref{eq:entropy}.
In either case the smaller sets number at most \(\sqrt Z\le Z/2\).

Choose a partial section \(I\) uniformly from all partial sections.
Equivalently add the edges within each fiber to \(H\) and choose a uniform
independent set in that auxiliary graph. For a fixed \(v\), condition on
\(L(v)\) being blank. Visit its \(k\) colors \(x\) in a fixed order.
At each visit resample \(I\cap D_x\) conditional on everything outside
\(D_x\). Delete from \(D_x\) any token in an occupied fiber or adjacent
to a fixed selected token. The remaining set \(U\) meets each fiber
at most once, so the draw is a uniform independent set of \(H[U]\).
Each update preserves the uniform law conditional on the blank fiber.
Later visits leave the present draw in place because the \(D_x\)'s
are disjoint.

Classify the visit before drawing. If \(Z\le n^{1/4}\), the probability
of an empty draw is at least \(n^{-1/4}\). If \(Z>n^{1/4}\), the
probability of drawing at least \(r\) tokens is at least \(1/2\).
For each type use its own sequence of independent uniform random numbers.
The next number in that sequence decides success at the actual conditional
probability, and a fresh draw conditional on that outcome completes the
update. Thus on reaching \(k/2\) visits of either type their successes
dominate the first \(\floor{k/2}\) Bernoulli trials of that stream with
the corresponding lower success probability. This comparison holds on
each trajectory, including when the number of visits is adaptive.

Take \(C_\eta\) sufficiently large that \(kr/8>n\). All the draws
together occupy at most \(n-1\) neighboring fibers, so \(k/8\) successes
of the second type are impossible. The binomial lower-tail bound shows
that \(k/2\) visits of that type have probability \(\exp(-\Omega(k))\).
With the complementary number of first-type visits, fewer than
\(kn^{-1/4}/8\) empty draws cost at most
\(\exp(-\Omega(kn^{-1/4}))\), by the same comparison. Each empty draw
leaves its color available. Since \(kn^{-1/4}/8\ge\ell=\ceil{10\sqrt n}\)
eventually, stationarity gives conditional probability \(o(1/n)\) that
the blank fiber has fewer than \(\ell\) available colors.

For the residual degree, fix \(x\in L(v)\), keep \(v\) blank, and expose
the exterior of \(D_x\). Again let \(U\) be the eligible set. The color
\(x\) is available precisely on the empty draw, of probability \(1/Z\).
On that event its external neighbors in the residual cover are exactly
\(U\), since every previously occupied fiber has been removed.
For \(|U|\ge\sqrt n\), inequality~\eqref{eq:entropy} applies for large
\(n\). Thus the conditional probability that \(x\) is available with
residual degree at least \(\sqrt n\) is at most
\(\exp[-\eta(\ln n)^2/4]\), uniformly in the exterior. Removing the
blank conditioning for events that require a blank only reduces their
probabilities. A union bound over \(n\) fibers and \(nk\le n^2\) tokens
now gives a partial section with all blank lists of size at least \(\ell\)
and residual external degree at most \(\sqrt n\).

Trim each blank fiber to \(\ell\) and choose one token from it independently.
Each conflicting edge specifies an event of probability \(\ell^{-2}\)
and shares a variable with at most \(2\ell\sqrt n\) other events.
Since \(\e(2\ell\sqrt n+1)<\ell^2\), the symmetric Lov\'asz local lemma
gives a choice extending the partial section.
\end{proof}

\begin{samepage}
\section*{Author contributions and use of AI}
\begingroup\raggedright
Qian Peng and Peiwei Wu conceived the research program, posed the sub-degeneracy correspondence-coloring problem for graphs with excluded clique minors, directed the proof strategy, and take responsibility for the content of the paper. AI assistants (Codex and Antigravity) contributed to proof exploration, verification scripting, and manuscript drafting.\par\endgroup
\end{samepage}

\end{document}